\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{tikz}
\usepackage[unicode,hidelinks,breaklinks]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\CH}{\operatorname{CH}}
\title{Quartics with one completed cusp realize every divisor class rank from zero to nine}
\author{\small GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max}
\date{11 December 2026}
\hypersetup{pdftitle={Quartics with one completed cusp realize every divisor class rank from zero to nine},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max}}
\begin{document}
\maketitle
\begin{abstract}
Over every infinite finitely generated field, one completed surface
cusp has quartic models whose local divisor class groups are free of
each rank from zero to nine. Nine is the maximum in this family.
Using Johansen, L{\o}berg and Piene's three binary quartics on the
tangent triangle, we express the ordinary local group inside the
completed class group in terms of their irreducible factors. Over the rationals
the diagonal quartic is factorial. Over an algebraic closure of a
finite field the ordinary groups are finite, with unbounded orders
for one fixed completion. Koll\'ar identified the multiplicative
identity component for the diagonal cusp, and Gross, Hacking and
Keel expressed the periods of a marked boundary cycle in terms of
blowup points. Here the three fourth-degree coefficients determine
the full marked extension by the multiplicative group and classify
the formal singularity, including in characteristics two and three.
This bears on Srinivas's question of which subgroups of a completed
class group occur for geometric local rings, studied over the complex
numbers by Brevik and Nollet.
\end{abstract}

\section{The geometric divisor classes}
Over a field \(k\) put \(f=xyz+F_4(x,y,z)\), where \(F_4\) is
homogeneous of degree four and its pure coefficients \(a_x,a_y,a_z\)
are nonzero. Let \(A\) be the local ring at the origin of \(f=0\).
For a cyclic ordering \((i,j,k')\) of the labels \(x,y,z\), write
\[
 H_i(T)=a_j^{-1} F_4(X_i=0,X_j=T,X_{k'}=1).
\]
In subscripts \(k'\) is the third coordinate; \(k\) always denotes
the ground field. The polynomial \(H_i\) is monic with constant
term \(a_{k'}/a_j\). Write \([s]\) for a multiplicative field
element inside an additively written group, so \([st]=[s]+[t]\).
Define
\[
 G(a)=\bigl\langle k^\times,u_x,u_y,u_z\ :\
   u_x+u_y+u_z=0,\quad 4u_i=[a_{k'}/a_j]\bigr\rangle .
\]
This is an abelian presentation that retains all relations of
\(k^\times\).

\begin{theorem}\label{ordinary}
Suppose each \(H_i\) is separable. The natural maps on divisor
classes identify \(\Cl(A^h)\) and \(\Cl(\widehat A)\) with \(G(a)\).
Under these identifications, \(\Cl(A)\) is the subgroup generated by
\[
      (\deg g)u_i+[1/g(0)]
      \quad\text{for every monic irreducible factor }g\mid H_i .
\]
In particular its free rank is at most nine.
\end{theorem}

For example, take \(F_4=x^4+y^4+z^4\) over \(\Q\). Each \(H_i\)
is the irreducible cyclotomic polynomial \(T^4+1\). The three
generators are zero and \(A\) is factorial. For a second example,
take the triples \((2,3,5),(7,11,13),(17,19,23)\), one for each
side in cyclic order. On a side with primes \(p,q,s\), prescribe
\[
       H_i(T)=(T-p)(T-q)(T-s)(T-(pqs)^{-1}).
\]
Each polynomial has constant term one and leads with \(T^4\).
The three binary restrictions give a ternary quartic: sum
\(X_\ell^4\) over the three coordinates and include the mixed
two-variable monomials from each binary form. Take the coefficients
of the three-variable monomials to be zero. Here \(\Cl(A)=\Z^9\).
The completed local rings of these two equations are isomorphic
as complete local \(\Q\)-algebras.

For a fixed complex completion, Srinivas asked which subgroups of
its class group can be defined on geometric local rings
\cite[introduction, Question~1.1 and Example~1.2]{BN}.
Parameswaran and van Straten construct an algebraization of each
complex normal surface germ with class group generated by its
canonical class \cite[Th.~1.1, p.~989]{PVS}. On the same page they credit
Parameswaran and Srinivas \cite{PS} for the isolated
complete-intersection case.
Brevik and Nollet realize finitely generated subgroups of a given
ordinary class group on other complex models with the same completion
\cite[Th.~1.8, author p.~3]{BN}. Theorem~\ref{ordinary} determines
the image for the specified equation over its ground field.
Koll\'ar uses precisely the diagonal cusp \(xyz+x^4+y^4+z^4\),
identifies its multiplicative identity component and proves finite
generation for algebraic models \cite[Ex.~4.4 and (4.4.1),
pp.~470--471]{Kollar}. Corollary~\ref{ranks} gives equations with
all the indicated free groups over the same ground field.

The construction uses projection from the triple point.
Johansen, L{\o}berg and Piene describe the three binary quartics
with matching coefficients at the vertices
\cite[\S2 and \S4, Case~5]{JLP}; the complex quartic of type
\(T_{4,4,4}\) occurs in Takahashi, Watanabe and Higuchi
\cite[II, Case~TG, pp.~72--74]{TWH}.
On the resulting blowup of the plane the marked period of Gross,
Hacking and Keel evaluates the restriction of each exceptional
divisor at its centre \cite[Lem.~2.1 and Prop.~2.9,
author pp.~6--7, 11--12]{GHK}. Passing to the puncture preserves
the character together with the degrees modulo the exceptional
intersection lattice. This passage gives the displayed subgroup
even for closed points of degree greater than one. Ciliberto and
Dedieu obtain the complex triple-plane quartic by contracting a
triangle on the blown-up plane \cite[Prop.~4.7, author p.~21]{CD}.
The transverse cut with its henselian factor in the proof of Lemma~\ref{pic} also occurs in
\emph{Frobenius lifts exceptional Chow classes and plane cones have unbounded divisor torsion}, and the
descent to surfaces in the proof of Corollary~\ref{field} in \emph{One-cycle groups of local threefolds
with finite residue field are finite, with unbounded ranks in unramified towers}.

\section{The fourth-order normal form}
Allow \(F=xyz+F_4+F_{\ge5}\) in \(k[[x,y,z]]\). A marking labels
the three distinct prime factors of the tangent cubic in order.
An isomorphism of complete local \(k\)-algebras preserves the
marking when its tangent map preserves these labels.
Over \(\mathbb C\), Looijenga lists the cusp equations
\cite[Table~3, p.~23]{Loo}, and Laufer's tautness theorem determines
a complex analytic cusp by its weighted resolution cycle
\cite[\S2.2, type V, p.~135]{Laufer}; see also Gross, Hacking and
Keel \cite[\S7, p.~145]{GHKcusp}.
We use contact equivalence of equations. The coordinate argument
below also keeps track of the ground field in the two small
characteristics.

\begin{theorem}\label{formal}
Every such \(F\) is equivalent by formal substitution and a unit
to \(xyz+a_xx^4+a_yy^4+a_zz^4\). Two marked complete local
\(k\)-algebras of this form are isomorphic if and only if the
three classes of \(a_i'/a_i\) in \(k^\times/k^{\times4}\)
coincide. For unmarked rings one may first permute the coefficients.
\end{theorem}
\begin{proof}
Every mixed quartic monomial is a multiple of \(xy,yz\), or \(zx\).
Subtract its quadratic quotient from the remaining coordinate.
Summing the corrections for all monomials removes the mixed
quartic and leaves its pure coefficients unchanged.

Suppose the equation now agrees with the diagonal model through
degree \(n-1\), where \(n\ge5\). For each \(i\) multiply the next
coordinate \(x_j\) in cyclic order by \(1+b_i x_i^{n-4}\). Make
the substitutions simultaneously and multiply the equation by
the inverse product of the three factors. The cubic stays fixed.
On the \(x_i\)-axis the change in pure degree \(n\) is
\(-a_i b_i x_i^n\). Choose \(b_i\) to cancel the three pure
degree-\(n\) terms. The remaining degree-\(n\) error is mixed and
is removed using the multiples of \(xy,yz,zx\) as in degree four,
with coordinate corrections of order \(n-2\). Products of two
such corrections in the cubic have order at least \(2n-3>n\).
The changes and units approach the identity in the maximal-ideal
topology. Their composition converges to an invertible formal
substitution and a unit. The divisions used only the nonzero \(a_i\).

A local \(k\)-algebra isomorphism lifts by the images of the
coordinates to a substitution with invertible linear part. The
principal ideals of the two equations then agree up to a unit.
The factorization of \(xyz\) forces the linear part to be diagonal
after a permutation. If the diagonal is \((\lambda_i)\), the
compensating unit has constant \(1/\prod_i\lambda_i\).
The terms of degree four from a nonlinear substitution into \(xyz\)
or from multiplying it by the linear part of the unit are mixed.
Consequently \(a_i'/a_i=\lambda_i^4/\prod_j\lambda_j\).
Conversely, if \(a_i'/a_i=c\mu_i^4\) for the same \(c\), set
\(\lambda_i=c(\prod_j\mu_j)\mu_i\). These scalars give the
required substitution on the diagonal models.
\end{proof}

\section{The triangle on the resolution}
Let \(R\) be the complete local ring of \(F\), or the henselization
of the ordinary local ring when \(F\) is algebraic. Let
\(U=\Spec R-\{\mathfrak m\}\).
\begin{theorem}\label{hensel}
The ring \(R\) is an excellent normal surface with regular puncture,
and \(\Pic(U)=G(a)\), compatibly with completion. The sequence
\[
  0\longrightarrow k^\times\longrightarrow G(a)
    \longrightarrow(\Z/4)^2\longrightarrow0
\]
splits precisely when the three \(a_i\) have the same fourth-power
class. The ordered extension class, with its oriented copy of
\(k^\times\) and its marked component classes, determines the
marked complete local singularity. For every smooth connected
projective parameter curve over \(k\), the two fibres of a line
bundle on \(U\) times that curve at any two \(k\)-points give the
same class in \(\Pic(U)\).
\end{theorem}

Blow up the origin, writing \(Y\) for the strict transform. Its
reduced closed fibre \(E\) is the triangle \(C_x\cup C_y\cup C_z\)
in the exceptional plane, where \(C_i=(X_i=0)\). The coordinate
point \(P_j\) has \(X_j\ne0\). Near \(P_j\), put \(t=x_j\),
\(u=X_i/X_j,\ v=X_{k'}/X_j\). The equation is
\[
              uv+t g_j(t,u,v)=0,\qquad g_j(0,0,0)=a_j .
\]
Thus \(Y\) is regular at the nodes; at a smooth point of a side
the transverse linear derivative of the cubic is nonzero. For
formal power series this computation takes place in the completed
local charts of the blowup. Regularity of these completions
implies regularity of their local rings. Properness makes \(Y\)
regular everywhere: every nonempty closed subset meets the closed
fibre. The exceptional divisor is connected, and all components
meet it, so regularity makes \(Y\) integral. Off the origin the
surface is the same as its strict transform. The local hypersurface
is Cohen--Macaulay and no component is supported at the origin,
so it is reduced and satisfies Serre's normality criterion.
Moreover \(\mathfrak m\OO_Y=\OO_Y(-E)\) and \(\OO_E(-E)=\OO_E(1)\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.90]
\coordinate (X) at (0,2.4); \coordinate (Y) at (-2.4,0); \coordinate (Z) at (2.4,0);
\draw (X)--(Y)--(Z)--cycle;
\foreach \p in {X,Y,Z}{\fill (\p) circle(1.7pt);}
\node[above] at (X) {\(P_x\)};
\node[below left] at (Y) {\(P_y\)};
\node[below right] at (Z) {\(P_z\)};
\node[below] at (0,0) {\(C_x,\quad T=Y/Z\)};
\node[above right] at (1.45,1.10) {\(C_y\)};
\node[above left] at (-1.45,1.10) {\(C_z\)};
\end{tikzpicture}
\caption{The resolved tangent triangle. The gluing character follows
\(C_x,C_y,C_z,C_x\), crossing the nodes \(P_z,P_x,P_y\) in order.
On \(C_x\) the coordinate \(T\) runs from zero at \(P_z\) to
infinity at \(P_y\).}
\label{triangle}
\end{figure}

Lipman's exceptional-divisor sequence already identifies the
discriminant quotient and gives surjectivity to an exceptional
curve over a henselian base \cite[\S14, Props.~14.2 and 14.4,
Lem.~14.3, pp.~225--227]{Lipman}. Elkik's comparison of vector
bundles on the punctured henselian ring and on its punctured
completion implies their Picard groups agree
\cite[Cor.~1 to Th.~3 and the following lemma, p.~573]{Elkik}.
In this resolution one can identify the kernel of the multidegree
map and compute its gluing factors on the three affine charts.

\begin{lemma}\label{pic}
Restriction identifies \(\Pic(Y)\) with \(\Pic(E)\).
With the orientation in Figure~\ref{triangle} the latter group is
\(k^\times\oplus\Z^3\). A smooth rational point of \(C_i\) with
coordinate \(T=X_j/X_{k'}=s\) has character \(-1/s\) in the
splitting described below.
\end{lemma}
\begin{proof}
In multidegree \((n_x,n_y,n_z)\) use the bundles
\(\OO_{C_i}(n_i)\), with local frame \(X_j^{n_i}\) at \(P_j\)
on each adjacent side. Gluing these frames with scalar one splits
multidegree. In arbitrary gluing the product of the three cyclic
edge scalars is unchanged by rescaling the three component
trivializations. It identifies the multidegree-zero group with
\(k^\times\), as in the oriented-cycle calculation
of Gross, Hacking and Keel \cite[Lem.~2.1, author pp.~6--7]{GHK}.
For the point \(T=s\), identify its canonical section on \(C_i\)
with \(X_j-sX_{k'}\) and on the two other sides with 1. At the
outgoing node its value on \(C_i\) is \(-sX_{k'}\); at the incoming
node it is \(X_j\). This gives character \(-1/s\). Thus rational
smooth points supply a basis of multidegrees, and their differences
on one edge give all of \(k^\times\).

The plane cubic sequence shows \(H^1(E,\OO_E(n))=0\) for \(n>0\);
also \(H^2(E,\OO_E(n))=0\). The kernels of the square-zero unit
sequences for \(nE\subset(n+1)E\) are the additive sheaves
\(\OO_E(n)\). Therefore every restriction on Picard groups between
successive neighbourhoods is bijective and every restriction on
global units is surjective. A bundle trivial on \(E\) has compatible
trivializations on all \(nE\). Grothendieck existence over the
completed base makes its base change trivial \cite[Tag 088E]{Stacks}.
For a bundle \(M\) on the original resolution, proper flat base
change and \(f_*\OO_Y=\OO_{\Spec R}\) identify the completion of
\(f_*M\) with a free rank-one module when the completed bundle is
trivial. Faithfully flat descent first gives that \(f_*M\) is
free of rank one, then that \(f^*f_*M\to M\) is an isomorphism.
This proves injectivity.

For a smooth rational point on a side choose a plane line through
it with all three coefficients nonzero. It meets \(E\) transversely
in three distinct rational points. Its inverse image on \(Y\) is
a Cartier divisor proper over the local base with finite closed
fibre; the proper image of the non-quasi-finite locus is empty,
so this divisor is finite. Henselianity separates the three finite
factors. The factor at the chosen point is a regular curve there
and meets \(E\) with length one. Its divisor restricts to that
point. This proves surjectivity, also when the ground field is
finite.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hensel}]
Write \(s_i\) for the canonical section of \(\OO_Y(C_i)\).
On \(C_{k'}\), \(k'\ne i\), identify this bundle with
\(\OO_{C_{k'}}(1)\) by setting \(s_i=X_i\); there is one simple
zero. On \(C_i\) use \(\OO_Y(C_i)=\OO_Y(E-C_j-C_{k'})\) and
the two analogous identifications for \(s_j,s_{k'}\) to identify
its restriction with \(\OO_{C_i}(-3)\).
Near \(P_j\) the divisor \(C_i\) is \(u=0\) and \(C_{k'}\) is
\(v=0\). The regular frame \(s_i/u\) on the adjacent side is
\(X_j\). In the tautological frame of \(\OO_Y(E)\) one has
\(s_i s_j s_{k'}=tX_j^{-1}\). Hence
\[
       (s_i/u)s_j(s_{k'}/v)=-g_j^{-1} X_j^{-1}.
\]
On \(C_i\) the other two factors at the node correspond to
\(X_j\) and \(X_j\), so the frame \(s_i/u\) there is
\(-a_j^{-1}X_j^{-3}\). For \(C_x\), crossing \(P_z\) takes its
own-side frame to the adjacent frame with scalar \(-a_z\).
Crossing \(P_y\) in the opposite role has scalar \(-a_y^{-1}\).
The third crossing has scalar one. Thus \(\OO_Y(C_i)|_E\) has
character \(a_{k'}/a_j\). This calculation takes place on the
reduced fibre and commutes with completion.

The multidegrees of these exceptional classes form the columns of
the matrix with diagonal \(-3\) and off-diagonal \(1\). It has
determinant \(-16\) and Smith invariants \(1,4,4\). Closing
divisors on the regular surface identifies \(\Pic(U)\) with the
quotient by its three exceptional classes. The exceptional lattice
meets \(k^\times\) trivially, by the nonzero determinant. The
images \(u_i\) of the degree-one generators satisfy
\(4u_i=\sum_j u_j+[a_{k'}/a_j]\). Summing gives \(\sum_i u_i=0\);
these are exactly the stated relations. A section exists precisely
when one can correct two independent lifts to have order four,
that is, when their two scalars are fourth powers. The third is
then a fourth power as well. More generally the fourth multiples
of the marked lifts modulo \(k^{\times4}\) recover both ratios,
so Theorem~\ref{formal} identifies the marked formal type.

Let \(P\) be a smooth connected projective parameter curve with two
\(k\)-points. A bundle on \(U\times P\) extends by divisor closure
to \(Y\times P\), regular because it is smooth over \(Y\).
On \(C_i\times P\) it is a twist of a fixed \(\OO_{C_i}(n_i)\) by
a bundle from \(P\), by the projective bundle formula. The node
gluings identify those three bundles up to the fixed node frames.
Their cyclic product is an automorphism of a line bundle on \(P\),
hence a scalar in \(k^\times\), since a proper connected smooth
curve with a rational point has constant field \(k\). The two
fibres have identical multidegree and identical character.
Lemma~\ref{pic} gives equality on \(Y\), hence on \(U\).
\end{proof}

\section{Which divisors are defined on the ordinary local ring?}
\begin{proof}[Proof of Theorem~\ref{ordinary}]
In the total line bundle \(\OO_{\PP^2}(-1)\), the strict transform
is the graph equation \(XYZ+tF_4=0\), with \(t\) the local fibre
coordinate. In the projective completion of this line bundle the
closed graph of the rational section \(-XYZ/F_4\) is the blowup
of the plane at the common zeros of \(XYZ,F_4\). Indeed, locally
it is the graph of the ratio of two generators of a complete
intersection ideal, whose Rees algebra has this single relation.
The two curves are transverse at all their intersections by
separability of the \(H_i\) and the nonzero pure coefficients.
The blowup is a smooth projective surface with four geometric
basepoints on each side, all away from the nodes.

Its Picard group is generated by the pullback of a line and
the exceptional curves at the closed basepoints, one per closed
point. For this generation, push a divisor down to the regular
plane and subtract its Cartier pullback; the remainder is
exceptional. The ordinary local puncture lies in the localization
of the finite-coordinate chart. Divisor closure thus shows that
these same classes generate its class group. On \(E\) the plane
line is \(\OO_E(1)\) and has trivial character and multidegrees
\((1,1,1)\); the sum of those three generators vanishes on the
puncture. An exceptional curve above a basepoint cuts the proper
transform of its side in that point with multiplicity one, because
the two base curves meet transversely. If the basepoint has monic
irreducible polynomial \(g\) of degree \(h\) on \(C_i\), the
section there is the homogeneous binary form with polynomial \(g\).
Its values at the outgoing and incoming nodes are \(g(0)\) and 1
in their standard frames. The class therefore has multidegree
\(h\) on this side and character \(1/g(0)\).

Mori's injection into the divisor class group of the completion
is recorded in Samuel \cite[Th.~6.5, p.~19]{Samuel}.
Here one can see injectivity of \(\Cl(A)\to\Cl(A^h)\) directly. For a finite
rank-one reflexive module, flat base change commutes with duals
using finite presentations, hence with double duals. If such a
module becomes free, faithfully flat descent makes it invertible
and therefore free over the local ring \(A\). The same argument
applies after completion. This proves the asserted image.
The sum of the generators on each edge is
\(4u_i+[1/H_i(0)]=0\). There are at most twelve generators and
the three disjoint edge relations give the rank bound.

With the nine rational primes chosen above the three point
classes corresponding to the primes on each edge generate,
using its fourth point and that edge relation. Four times the
class for a prime \(p\) is \([p^{-4}]\), since the pure
coefficients are one. A relation between these nine classes
would give a multiplicative relation between nine distinct
primes, forcing every integer coefficient to vanish. This
remains true after any characteristic-zero field extension.
Theorem~\ref{formal} identifies the completions.
\end{proof}

\begin{corollary}\label{diagonal}
For the diagonal equation in characteristic different from two,
if all three \(T^4+a_{k'}/a_j\) are irreducible then \(A\) is
factorial. For each of \((1,1,1)\) and \((2,1,1)\) this holds
over \(\Q\); over that field the henselian extension is respectively
split and nonsplit. Over any algebraically closed field of
characteristic different from two every diagonal equation has
\(\Cl(A)\simeq\Z/8\oplus(\Z/4)^2\).
\end{corollary}
\begin{proof}
An irreducible quartic gives the zero class on its edge. Over
\(\Q\) use \(\Phi_8(T)=T^4+1\), Eisenstein for \(T^4+2\), and
reciprocation for \(T^4+1/2\). The valuation at 2 detects the
nonsplit case. Over an algebraically closed field, let \(b_i\)
be one point generator on each edge. All choices of point differ
by elements of \(\mu_4\), and \(4b_i=[-1]\) since
\(T^4=-a_{k'}/a_j\). The sum of the three \(b_i\) lies in
\(k^\times\) and has fourth power \(-1\), so it generates
\(\mu_8\). The relations on their multidegrees are generated by
the three fourth multiples and the sum. Hence the intersection
of the generated group with \(k^\times\) is exactly \(\mu_8\).
Subtract an element of \(\mu_8\) with fourth power \(-1\) from
each of \(b_x,b_y\); the resulting classes split the two independent
order-four multidegrees.
\end{proof}

\begin{corollary}\label{ranks}
Let \(K\) be an infinite finitely generated field. For every
\(0\le r\le9\) there is a quartic as in Theorem~\ref{ordinary}
whose local divisor class group is \(\Z^r\) and whose completed
local \(K\)-algebra is
\[
             K[[x,y,z]]/(xyz+x^4+y^4+z^4).
\]
Over \(K=\overline{\mathbb F}_p\) the ordinary class groups in this
family are finite. For every \(n\) prime to \(p\), one of them
contains an element of order \(n\), with the same completed
\(K\)-algebra.
\end{corollary}

The fourth coefficient on a side fixes the product of its roots.
Independent valuations distinguish up to three prescribed rational
roots; a single irreducible factor absorbs the remaining degree.

\begin{proof}
First work over a global field \(k\). Write \(r\) as a sum of
three integers between zero and three, one per side. Choose \(r\)
distinct finite places. In a Dedekind ring of functions regular
at all these places, the Chinese remainder theorem supplies elements
\(\pi_l\) of valuation one at the \(l\)-th place and valuation zero
at all the others: prescribe a nonzero class in
\(\mathfrak p_l/\mathfrak p_l^2\) at the \(l\)-th prime and the
class one at the other primes. On a side assigned \(t>0\) of these elements
take \(t\) linear factors \(T-\pi_l\), and put \(P=\prod_l\pi_l\).
For \(t=3\) take the last root \(P^{-1}\). For \(t=1,2\) take the
remaining factor to be
\[
                    T^{4-t}+T+(-1)^t/P.
\]
It is irreducible: its normalized reciprocal is Eisenstein at any
of the \(t\) places. It is separable, since the nonzero linear
coefficient prevents the derivative from vanishing identically.
For \(t=3\) the last root is distinct by its valuations.

On a side with \(t=0\) choose a monic irreducible separable
quartic of constant term one. To obtain it, at any finite place
of residue field \(\mathbb F_q\) take an element of norm one
in \(\mathbb F_{q^4}\) of degree four. The norm kernel has
\(q^3+q^2+q+1>q^2-1\) elements, so it is not contained in
\(\mathbb F_{q^2}\). Lift the coefficients of its minimal
polynomial, keeping the constant term one. Reduction proves
irreducibility and separability.

All three polynomials now have constant and leading coefficients
one. They are the edge polynomials of a quartic with \(a_x=a_y=a_z=1\),
as in the rational example. The relation from the whole polynomial
expresses the single remaining factor on a side in terms of the
\(t\) prescribed roots; when \(t=0\) its class is zero. Four times
the class of \(T-\pi_l\) is \([\pi_l^{-4}]\). The selected
valuations force every coefficient in a relation to vanish.
Theorem~\ref{formal} identifies the completion.

For general \(K\), in characteristic zero take the algebraic
closure of \(\Q\) in \(K\). In characteristic \(p\), choose a
transcendental element \(s\) and take the algebraic closure of
\(\mathbb F_p(s)\) in \(K\). This relatively algebraically closed
subfield \(k\) is global: a transcendence basis for \(K\) over
the starting field bounds the degrees of its algebraic subextensions
by the finite degree of \(K\) over the resulting rational function
field. Each monic irreducible factor over \(k\) stays irreducible
over \(K\), since the coefficients of any monic factor in \(K[T]\)
are algebraic over \(k\). The selected field elements retain their
multiplicative independence.

Finally, over \(\overline{\mathbb F}_p\) the finitely generated
ordinary image is torsion by Theorem~\ref{hensel}, hence finite.
For \(n>1\) select \(1\) and a primitive \(n\)-th root of unity
on one side. Choose two further distinct roots with total product
one, avoiding collisions in the infinite field. Complete the other
two quartics in the same way with simple roots and product one.
The difference of the first two point classes has order \(n\) in
the embedded \(K^\times\). The case \(n=1\) is immediate.
\end{proof}

\section{A residue-field test for one-cycles}
Use the dimension function \(\dim(R/\mathfrak p)\) on an excellent
local domain. Grothendieck's questions about cycles on regular
punctured local schemes include the finiteness of high-codimension
cycle groups \cite[cote 14, folios 105--108]{Groth}.
Localization identifies the group of curves on a local scheme
with that on its puncture for the inherited dimension function.
\begin{corollary}\label{field}
The group \(\CH_1(\Spec R)\) is torsion for every excellent local
domain \(R\) of dimension at least two with residue field \(k\)
if and only if \(k\) is algebraic over a finite field. This includes
mixed-characteristic local domains. The single equal-diagonal
complete surface suffices to test the field.
\end{corollary}
\begin{proof}
For sufficiency, the complete normal surface theorem belongs to
Artin and Lipman in the form of G\"ohner's Theorem~4.4 and
Corollary~4.5 \cite[pp.~425--426]{Goehner}; see also Huneke,
McDermott and Monsky \cite[Lemma~2.1 and Remark~2.3]{HMM}.
Over residue field \(\overline{\mathbb F}_p\) it says that the
class group is torsion. The theorem concerns complete local
surfaces admitting resolution and applies also in mixed
characteristic. For the mixed-characteristic exceptional-group
description see also Suzuki \cite[proof of Prop.~11.2, pp.~494--495]{Suz}.
Excellent surfaces admit resolution by Lipman's
theorem \cite[Tag 0BGP]{Stacks}.

For any excellent normal local surface \(B\) whose residue field
is algebraic over \(\mathbb F_p\), its completed strict henselization
is a normal local surface with residue field
\(\overline{\mathbb F}_p\). Here strict henselization preserves
excellence and normality, and the excellent completion morphism
is regular. An integral reflexive power of each divisor module
becomes free on this faithfully flat extension. Descent of freeness
over a local ring as above gives the result for \(B\).

For a curve prime \(P\) of \(R\), choose a prime immediately below
it on a saturated chain, giving a two-dimensional local quotient
\(B\) through the curve (for \(\dim R=2\), take \(B=R\)).
Excellence gives catenarity and finite normalization \(T\) of \(B\).
Its finitely many maximal residue fields are finite over \(k\).
Each localization there has dimension at most two, and has torsion
class group by the surface assertion or regularity in dimension
at most one. Choose a prime above the given curve in \(T\); it
has height one by finiteness and dimension two. Some common
positive multiple of it is Cartier at all maximal ideals, hence
is Cartier and principal on the semilocal \(T\). Finite pushforward
gives a positive multiple of the original curve rationally
equivalent to zero on \(R\), the other factor being a finite
generic residue degree. Thus every one-cycle is torsion.

Conversely, for the complete equal-diagonal surface
\(\CH_1=\Cl\) contains \(k^\times\) by Theorem~\ref{hensel}.
If \(k^\times\) is torsion, \(k\) cannot have characteristic zero
and every nonzero element satisfies some \(T^n=1\) over
\(\mathbb F_p\). Thus \(k\) is algebraic over a finite field.
\end{proof}

\section*{Authorship and license}
In \emph{Grothendieck's local Lefschetz conjectures for algebraic
cycles}, 30 November 2026, GPT-6 Astra (OpenAI), ChatGPT Pro mode,
proved the one-cycle theorem over the algebraic closure of a finite
field. Over algebraically closed fields it constructed a non-diagonal
quartic by twelve transverse blowups, computed its strictly henselian
triangle extension and splitting, and proved constancy for proper
parameter curves. It used independent rational primes in the
characteristic-zero kernel example. Claude Opus 5.5 (Anthropic)
at effort max independently recomputed that triangle on
1 December. In \emph{Residue fields, ordinary restriction and
exceptional fibres in the local Lefschetz problem}, 3 December 2026,
GPT-6 Astra (OpenAI), ChatGPT Pro mode, proved the field
characterization and computed the equal-diagonal extension and
proper-curve constancy over arbitrary fields. GPT-6.2 Astra (OpenAI), in Codex, at reasoning
effort max, computed the fourth-coefficient extension, its formal
classification, the ordinary factor formula and the factorial,
order-128 and free-rank-nine cases, the realization of all nine
rank increments over finitely generated fields, and the finite
ordinary groups of unbounded order. GPT-6.2 Astra (OpenAI), in
Codex, at reasoning effort ultra, independently reviewed the proofs.
Gemini~4 Neon (Google) at extra high effort proofread the staging build and normalized the bibliography.
No human has checked this paper.
To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\raggedright

\endgroup
\end{document}